\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{fancyhdr}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Mou Lin},pdftitle={Etale Nontrivial A2-Fibrations over the Affine Plane}}
\usepackage{xurl}

\newcommand{\Aff}{\mathbb{A}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\pp}{\mathfrak{p}}
\newcommand{\mm}{\mathfrak{m}}
\newcommand{\qq}{\mathfrak{q}}
\newcommand{\lead}[1]{\widehat{#1}}
\newcommand{\Bneg}{B_{\le 0}}
\newcommand{\Wc}{\mathcal{W}}
\newcommand{\Wneg}{\mathcal{W}_{\le 0}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\lean}[1]{\texttt{#1}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\begin{document}

\thispagestyle{fancy}
\begin{center}
{\LARGE \'Etale Nontrivial $\Aff^2$-Fibrations over the Affine Plane}\\[14pt]
{\large Mou Lin}\\[4pt]
{\small Max Planck Computing and Data Facility, Gie\ss{}enbachstra\ss{}e~2, 85748 Garching, Germany}\\[2pt]
{\small \href{mailto:mou.lin@mpcdf.mpg.de}{mou.lin@mpcdf.mpg.de}}\\[8pt]
December 23, 2026
\end{center}

\begin{abstract}
\noindent We show that for every field $k$, all positive integers $e$ and $n$, and every polynomial $P\in k[z]$ of degree $m$ with $n(2m-1)<em(m-1)$, the polynomial $f=y+x^n(x^ez+y(yu+P(z)))$ is not a variable of $k[x,y,z,u]$, although it is a residual variable of $k[x][y,z,u]$ and becomes a variable after one variable is added. The $\Aff^2$-fibration $(x,f)\colon\Aff^4\to\Aff^2$ is locally trivial over the punctured plane but trivial over no \'etale neighborhood of the origin, disproving the Dolgachev--Weisfeiler Conjecture for fibers $\Aff^2$ in characteristic zero, and $f\colon\Aff^4\to\Aff^1$ is an $\Aff^3$-fibration which is not locally trivial in the \'etale topology. These polynomials include all but one of the polynomials that V\'en\'ereau listed as possible non-variables, and they disprove conjectures of V\'en\'ereau and of Lewis on residual variables. The proof replaces locally nilpotent derivations by substitutions, which work in every characteristic, and all results have been formally verified in Lean.
\end{abstract}

\section{Introduction}

The Dolgachev--Weisfeiler Conjecture of 1974 predicts that families of affine spaces are locally trivial: if $X$ is an affine scheme over a normal integral noetherian scheme $Y$ and the fiber of $X$ over every point $y\in Y$ is isomorphic to $\Aff^r_{\kappa(y)}$, then $X$ is locally isomorphic to $\Aff^r_Y$ in the Zariski topology \cite[3.8.5]{DW}. Over $\Aff^d$, the theorems of Bass, Connell and Wright \cite{BCW} and of Quillen and Suslin \cite{Q,Su} turn local triviality into triviality. In characteristic zero, the conjecture holds for fibrations by affine lines, and for $\Aff^2$-fibrations over smooth curves by Sathaye's theorem \cite{Sat83}; see Daigle and Freudenburg \cite[\S2.2]{DF} and Gupta's survey \cite{Gu}. Counterexamples with fibers $\Aff^3$ were found in 2026 by OpenAI \cite{OAI047} and by Asok, Dubouloz, Wendt and Wittich \cite{ADWW}. For fibers $\Aff^2$ over a surface, the conjecture has remained open, even for the $\Aff^2$-fibrations $\Aff^4\to\Aff^2$ that have been studied since the foundational work of V\'en\'ereau \cite{V,KZ04,BP}. We show that it fails in this case and that the failure persists in the \'etale topology.

Daigle and Freudenburg \cite{DF} gave a construction of affine fibrations which, in dimension four, yields the $\Aff^2$-fibrations defined by $k[x,f_n]\subset k[x,y,z,u]$, where $n\ge1$, $f_n=y+x^n(xz+y(yu+\lambda))$ and $\lambda=z^2+r(x)z+s(x)$ with $r,s\in k[x]$. For $\lambda=z^2$, these are the polynomials of V\'en\'ereau \cite{V}. Daigle and Freudenburg proved that $f_n$ is an $x$-variable for $n\ge3$ \cite[Lemma~4.1]{DF}, and Lewis proved this for V\'en\'ereau's polynomial with $n=2$ \cite{L13}; whether V\'en\'ereau's polynomial $f_1$ is a variable remains open \cite{KVZ,KZ04,L13,BP,Gu}. Blanc and Poloni \cite{BP} allowed $\lambda=P(z)$ of every degree at least $2$. They proved that the resulting polynomials are $1$-stable $x$-variables whose fibrations are locally trivial over the punctured plane, and that they are $x$-variables when $n>\deg P$. To our knowledge, no member of the family was known not to be a variable. V\'en\'ereau also listed the polynomials $y+x(x^ez+y(yu+z^m))$ with $e\ge1$ and $m\ge2$ as possible non-variables \cite[end of \S10.3]{V}.

We take $\lambda=P(z)$ and replace $xz$ by $x^ez$. Let $k$ be a field, let $B=k[x,y,z,u]$, let $e\ge1$, let $P\in k[z]$ have degree $m\ge2$, and let $Q(x,V)=x^{em}P(V/x^e)\in k[x,V]$. Let
\[
p=yu+P(z),\qquad v=x^ez+yp,\qquad w=\frac{x^{em}p-Q(x,v)}{y}.
\]
By Lemma~\ref{lem:coords}, the element $w$ lies in $B$, and $x$, $y$, $v$ and $w$ are algebraically independent over $k$. For $n\ge1$, let $f_{P,n,e}=y+x^nv$, and let $f_{P,n}=f_{P,n,1}$.

\begin{theorem}\label{thm:main}
Let $k$, $B$, $e$, $P$, $m$, $v$ and $w$ be as above, and let $n$ be a positive integer with
\begin{equation}\label{eq:ineq}
n(2m-1)<em(m-1).
\end{equation}
Let $L$ be a non-zero polynomial in one variable over $k$, let $h$ be an element of the ideal of $k[x,v,w]$ generated by $x^e$, $xv$ and $v^2$, let
\[
F=y+x^n\bigl(vL(w)+h\bigr),
\]
and let $A=k[x,F]\subset B$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The polynomial $F$ is a strongly residual $x$-variable and a $1$-stable $x$-variable of $B$, but it is not a variable of $B$.
\item The ring $A$ is a polynomial ring in $x$ and $F$, and $B$ is an $\Aff^2$-fibration over $A$ which is trivial over the complements of the lines $x=0$ and $F=0$, and hence locally trivial over $\Aff^2\setminus\{(0,0)\}$. There is no \'etale neighborhood of the origin $(x,F)=(0,0)$ over which the fibration is trivial, and the fibration is not trivial over the local ring of $A$ at the origin either; in particular, it is not locally trivial in the Zariski topology.
\item For every $\gamma\in k$, no automorphism of the $k$-algebra $B$ maps $(F-\gamma)B$ onto $xB$. For every non-zero $\gamma\in k$, the ring $B/(F-\gamma)B$ is isomorphic to $k^{[3]}$, and if $L=1$ and $h=0$, this also holds for $\gamma=0$.
\item As an algebra over the polynomial ring $k[F]$, the ring $B$ is trivial over $k[F,F^{-1}]$. There is no \'etale neighborhood of the prime ideal $Fk[F]$ over which $B$ is trivial, and $B$ is not trivial over $k[F]_{(F)}$ either. If $L=1$ and $h=0$, then $F\colon\Aff^4\to\Aff^1$ is an $\Aff^3$-fibration which is not locally trivial in the \'etale topology.
\end{enumerate}
\end{theorem}

For $L=1$ and $h=0$, the polynomial $F$ is $f_{P,n,e}$. For $e=1$, it is the polynomial of Blanc and Poloni, and inequality \eqref{eq:ineq} holds exactly when $m\ge2n+1$ (Section~\ref{sec:proof}). Part~(ii) follows from a stronger statement: for every field $K$ containing $k$, the base change of $B$ along the homomorphism $A\to K[[s,t]]$ with $x\mapsto s$ and $F\mapsto t$ is not a polynomial ring over $K[[s,t]]$ (Proposition~\ref{prop:formal}).

\begin{corollary}\label{cor:venereau}
Let $e\ge1$ and $m\ge2$ be integers with $(e,m)\neq(1,2)$, and let $f=f_{z^m,1,e}=y+x(x^ez+y(yu+z^m))$. For every field $k$, the polynomial $f$ is a strongly residual $x$-variable and a $1$-stable $x$-variable of $B$ which is not a variable of $B$. The $\Aff^2$-fibration $(x,f)\colon\Aff^4\to\Aff^2$ is locally trivial over $\Aff^2\setminus\{(0,0)\}$ but trivial over no \'etale neighborhood of the origin, and $f\colon\Aff^4\to\Aff^1$ is an $\Aff^3$-fibration which is not locally trivial in the \'etale topology. For every $\gamma\in k$, the hypersurface $f=\gamma$ is isomorphic to $\Aff^3$, and no automorphism of $\Aff^4$ maps it onto a coordinate hyperplane.
\end{corollary}

\begin{proof}
We apply Theorem~\ref{thm:main} with $n=1$, $P=z^m$, $L=1$ and $h=0$. Inequality \eqref{eq:ineq} reads $2m-1<em(m-1)$, which holds for $m=2$ exactly when $e\ge2$, and for $m\ge3$ because $em(m-1)\ge2m$. Let $\gamma\in k$. Since $B/(f-\gamma)B\cong k^{[3]}$ is a domain, an automorphism of $\Aff^4$ which maps the hypersurface $f=\gamma$ onto the zero set of a coordinate $x_i\in\{x,y,z,u\}$ gives an automorphism of $B$ which maps $(f-\gamma)B$ onto $x_iB$. Composing it with the automorphism exchanging $x_i$ and $x$ contradicts Theorem~\ref{thm:main}(iii).
\end{proof}

By part~(ii), the Dolgachev--Weisfeiler Conjecture fails for $\Aff^2$-fibrations $\Aff^4\to\Aff^2$ over every field of characteristic zero, although our fibrations are locally trivial away from one point, and by part~(iv), it fails for $\Aff^3$-fibrations $\Aff^4\to\Aff^1$; in both cases, local triviality fails even in the \'etale topology. Part~(ii) contradicts a corollary of Dubouloz \cite[Cor.~8]{Dub}, whose proof has a gap noted by Blanc and Poloni \cite[footnote~1]{BP} and by Asok, Dubouloz, Wendt and Wittich \cite[footnote~17]{ADWW}. Strongly residual $x$-variables are residual variables of $k[x][y,z,u]$ \cite[Remark~2]{L14}, so part~(i) disproves the conjecture of V\'en\'ereau, stated by Kaliman, V\'en\'ereau and Zaidenberg \cite[Conj.~4.5]{KVZ}, that residual variables of $\C[x][y,z,u]$ are $x$-variables, as well as a conjecture of Lewis on strongly residual variables \cite[Conj.~5]{L14}. In two variables, residual variables over a noetherian ring containing $\Q$ are variables, by a theorem of Bhatwadekar and Dutta \cite[Thm.~3.2]{BD93}. Since $f_{P,n,e}=x^ny^2\cdot u+(y+x^{n+e}z+x^nyP(z))$ is linear in $u$ and its zero set is $\Aff^3$, Theorem~\ref{thm:main} also answers a question of Kaliman, V\'en\'ereau and Zaidenberg \cite[Problem~4.1]{KVZ} in the negative. Finally, by Corollary~\ref{cor:venereau}, every polynomial in V\'en\'ereau's list except his $f_1$ fails to be a variable. The smallest of them is the quartic $y+x^3z+xy^2u+xyz^2$, which differs from V\'en\'ereau's $f_1=y+x^2z+xy^2u+xyz^2$ in a single exponent.

The first OpenAI preprint \cite{OAI047} contains a residual variable in four variables over $\C[p]$ which is not a variable, and $\Aff^3$-fibrations over $\Aff^1$ and $\Aff^2$ which are not locally trivial. Asok, Dubouloz, Wendt and Wittich \cite{ADWW} extend that construction, again in relative dimension three, and a later OpenAI preprint \cite{OAI049} gives a different $1$-stable variable of $\C^{[4]}$ which is not a variable. Theorem~\ref{thm:main} treats relative dimension two, and in relative dimension three it shows that the failure of local triviality persists in the \'etale topology.

Our proof follows the degeneration method of Makar-Limanov \cite{ML} and of Kaliman and Makar-Limanov \cite{KML07}, as used in \cite{OAI047,OAI049,ADWW}, with locally nilpotent derivations replaced by substitutions, that is, homomorphisms $\Phi\colon B\to B[T]$ such that $\Phi(b)$ has constant term $b$ for every $b\in B$; unlike derivations, substitutions behave well in every characteristic. For suitable weights, the leading form of $F$ is $x^nv_0L(w_0)$, where $v_0$ and $w_0$ arise from $v$ and $w$ by replacing $P$ with its leading term $cz^m$ (Lemma~\ref{lem:weights}). A non-trivial substitution that fixes $F$ degenerates to one that fixes this leading form (Lemma~\ref{lem:leadsub}), and a non-trivial substitution that fixes $x$ and $v_0$ fixes only elements of $k[x,y,v_0,w_0]$, because of the relation $yw_0=-cv_0^m$ modulo $x$ (Lemma~\ref{lem:pole}). To reach \'etale neighborhoods, we run the argument over the formal neighborhood of the origin (Proposition~\ref{prop:formal}). These three steps are the new ingredients of the proof. The positive statements rest on an automorphism of $B[T]$ which fixes $x$, $v$ and $w$ and maps $y$ to $y+x^{e(m+1)}T$ (Lemma~\ref{lem:translation}).

Every numbered result of this paper has been formally verified in Lean~4 with the Mathlib library, over every field (Section~\ref{sec:lean}). We therefore use standard theorems freely and leave routine computations, all of which are checked in the formalization, to the reader. Section~\ref{sec:prelim} collects definitions and facts about substitutions. Section~\ref{sec:family} proves the fibration and stability statements and describes the fibers, Section~\ref{sec:proof} computes leading forms and proves the rigidity statement, Section~\ref{sec:formal} treats formal neighborhoods, and Section~\ref{sec:consequences} completes the proof.

\section{Preliminaries}\label{sec:prelim}

Throughout, $k$ is a field and all rings are commutative. For a ring $A$, we write $A^{[r]}$ for the polynomial ring in $r$ variables over $A$, $A_a$ for the localization of $A$ at the powers of $a\in A$, and $\kappa(\pp)=A_\pp/\pp A_\pp$ for a prime ideal $\pp$ of $A$.

Let $B=A^{[r]}$. An element $f\in B$ is a \emph{variable} over $A$ if $B=A[f]^{[r-1]}$, and a \emph{$q$-stable variable} over $A$ if it is a variable of $A^{[r+q]}$; for $A=k[x]$, we speak of $x$-variables. It is a \emph{residual variable} if its image in $\kappa(\pp)\otimes_AB$ is a variable for every $\pp\in\Spec A$, as in the work of Bhatwadekar and Dutta \cite{BD93} and of Dutta and Lahiri \cite{DL}. If $A=R[x]$, then $f$ is a \emph{strongly residual variable} if it is a variable of $B_x$ over $R[x^{\pm1}]$ and its image in $B/xB=R^{[r]}$ is a variable over $R$, as defined by Lewis \cite[Def.~1]{L14}.

Following Daigle and Freudenburg \cite{DF}, an $A$-algebra $B$ is an \emph{$\Aff^r$-fibration} if it is finitely generated and flat and $\kappa(\pp)\otimes_AB\cong\kappa(\pp)^{[r]}$ for every $\pp\in\Spec A$. It is \emph{trivial} if $B\cong A^{[r]}$, and \emph{locally trivial} if $B\otimes_AA_\pp\cong A_\pp^{[r]}$ for every $\pp\in\Spec A$. An \emph{\'etale neighborhood} of $\pp$ is an \'etale $A$-algebra $E$ together with a prime ideal of $E$ lying over $\pp$, and the fibration is trivial over it if $E\otimes_AB\cong E^{[r]}$. The fibration is \emph{locally trivial in the \'etale topology} if every prime ideal of $A$ has an \'etale neighborhood over which it is trivial.

\begin{theorem}[\cite{Stacks}, Tags~04GM and~08HQ]\label{thm:lift}
Let $S$ be a complete noetherian local ring with maximal ideal $\mm_S$, let $A\to S$ be a ring homomorphism, and let $\pp$ be the preimage of $\mm_S$ in $A$. Let $E$ be an \'etale $A$-algebra, let $\qq$ be a prime ideal of $E$ lying over $\pp$, and let $\sigma\colon\kappa(\qq)\to S/\mm_S$ be a homomorphism of $A$-algebras. Then there is a homomorphism of $A$-algebras $E\to S$ whose composition with $S\to S/\mm_S$ equals the composition of $E\to\kappa(\qq)$ with $\sigma$.
\end{theorem}

Indeed, $S$ is henselian by \cite[Tag~04GM]{Stacks}, and homomorphisms from \'etale algebras lift in this way to henselian local rings by \cite[Tag~08HQ]{Stacks}. We also use the following standard fact. If a domain $A$ of transcendence degree at least $r$ over $k$ is algebraic over the subalgebra generated by elements $a_1,\dots,a_r\in A$, for instance if $A$ is generated by these elements and the inverses of some of them, then $a_1,\dots,a_r$ are algebraically independent over $k$.

\subsection{Substitutions}\label{sec:subst}

Let $K$ be a field, let $D$ be a $K$-algebra which is a domain, let $D_0\subset D$ be a $K$-subalgebra, and let $T$ be an indeterminate. A \emph{substitution} of $D_0$ in $D$ is a homomorphism of $K$-algebras $\Phi\colon D_0\to D[T]$ such that $\Phi(a)$ has constant term $a$ for every $a\in D_0$, and a substitution of $D$ if $D_0=D$. It \emph{fixes} $a\in D_0$ if $\Phi(a)=a$, and it is \emph{trivial} if it fixes every element of $D_0$. The fixed elements form a subring containing $K$. In characteristic zero, a locally nilpotent derivation $\delta$ of $D$ defines the substitution $a\mapsto\sum_{i\ge0}\delta^i(a)T^i/i!$, whose fixed elements form $\ker\delta$.

\begin{lemma}\label{lem:factorial}
Let $\Phi$ be a substitution of $D$, and let $a,b\in D$ be non-zero. If $\Phi$ fixes $ab$, then $\Phi$ fixes $a$ and $b$.
\end{lemma}

\begin{proof}
Since $D$ is a domain, degrees in $T$ add under multiplication. The product $\Phi(a)\Phi(b)=ab$ has degree $0$, so $\Phi(a)$ and $\Phi(b)$ lie in $D$, and comparing constant terms gives $\Phi(a)=a$ and $\Phi(b)=b$.
\end{proof}

Let $D=K[x_1^{\pm1},\dots,x_s^{\pm1},x_{s+1},\dots,x_r]$, where $0\le s\le r$ and $x_1,\dots,x_r$ are algebraically independent over $K$, let $D_0=K[x_1,\dots,x_r]$, and grade $D$ by integer weights $\omega(x_i)$. Let $D_j$ be the $K$-span of the monomials of degree $j$, and let $\Wc(D)$ be the $K$-algebra of formal sums $a=\sum_{j\le N}a_j$ with $a_j\in D_j$ and $N\in\mathbb{Z}$, in which every component of a product is a finite sum. For non-zero $a\in\Wc(D)$, let $\deg a$ be the largest $j$ with $a_j\neq0$, and let $\lead a=a_{\deg a}$ be the leading form of $a$; we set $\deg0=-\infty$ and $a_\lambda=0$ for $\lambda\in\Q\setminus\mathbb{Z}$. Then $\deg(ab)\le\deg a+\deg b$, and the leading form of a product of non-zero elements of $D$ is the product of their leading forms. Let $D_{\le0}$ be the $K$-span of the monomials of non-positive degree.

\begin{lemma}\label{lem:leadsub}
Let $\rho\colon D_0\to\Wc(D)[T]$ be a homomorphism of $K$-algebras such that $\rho(a)$ has constant term $a$ for every $a\in D_0$, and suppose that $\rho(a)\neq a$ for some $a\in D_0$. For $a\in D_0$ and $i\ge0$, let $\rho_i(a)$ be the coefficient of $T^i$ in $\rho(a)$. Then there are a rational number $d$ and a non-trivial substitution $\Psi$ of $D_0$ in $D$ such that, for every non-zero $a\in D_0$ and every $i\ge0$,
\begin{equation}\label{eq:leadsub}
\deg\rho_i(a)\le\deg a+id\qquad\text{and}\qquad\bigl(\rho_i(a)\bigr)_{\deg a+id}=\Psi_i(\lead a),
\end{equation}
where $\Psi_i(\lead a)$ is the coefficient of $T^i$ in $\Psi(\lead a)$. In particular, $\Psi$ fixes $\lead a$ for every non-zero $a\in D_0$ fixed by $\rho$.
\end{lemma}

\begin{proof}
Since $\rho$ moves some element of $D_0$, it moves some $x_j$, so the finite set $I$ of pairs $(j,i)$ with $i\ge1$ and $\rho_i(x_j)\neq0$ is non-empty. Let $d$ be the maximum of $(\deg\rho_i(x_j)-\omega(x_j))/i$ over $(j,i)\in I$, and let $\Psi$ be the homomorphism with $\Psi(x_j)=\sum_{i\ge0}(\rho_i(x_j))_{\omega(x_j)+id}T^i$. Say that $X=\sum_iX_iT^i\in\Wc(D)[T]$ has weight at most $\lambda\in\Q$ if $\deg X_i\le\lambda+id$ for every $i$, with $\lambda$-part $\sum_i(X_i)_{\lambda+id}T^i$. Weights add under multiplication, and the $\lambda$-parts multiply. Each $\rho(x_j)$ has weight at most $\omega(x_j)$, with $\omega(x_j)$-part $\Psi(x_j)$, so for every monomial $M$ of $D_0$, the element $\rho(M)$ has weight at most $\deg M$, with $(\deg M)$-part $\Psi(M)$. For non-zero $a\in D_0$, only the monomials of degree $\deg a$ contribute to the $(\deg a)$-part of $\rho(a)$, which proves \eqref{eq:leadsub}. The constant term of $\Psi(x_j)$ is $x_j$, and if $(j,i)\in I$ attains $d$, then the coefficient of $T^i$ in $\Psi(x_j)$ is the leading form of $\rho_i(x_j)$, which is non-zero. Hence $\Psi$ is a non-trivial substitution. If $\rho$ fixes $a$, then \eqref{eq:leadsub} gives $\Psi(\lead a)=\lead a$.
\end{proof}

\section{The Family and Its Stabilization}\label{sec:family}

In this section, we prove the fibration and stability statements of Theorem~\ref{thm:main} (Proposition~\ref{prop:fibration}) and describe the fibers of $F$ (Lemmas~\ref{lem:BF} and~\ref{lem:zerofiber}). Throughout, $B=k[x,y,z,u]$, the integer $e$ is positive, the polynomial $P\in k[z]$ has degree $m\ge2$, the elements $Q$, $p$, $v$ and $w$ are as in the introduction, and $\Delta\in k[x,V_1,V_2]$ is the polynomial with $Q(x,V_1)-Q(x,V_2)=(V_1-V_2)\Delta(x,V_1,V_2)$.

\begin{lemma}\label{lem:coords}
The element $w$ lies in $B$, and
\begin{equation}\label{eq:w}
w=x^{em}u-p\,\Delta(x,v,x^ez),\qquad yw+Q(x,v)=x^{em}p.
\end{equation}
Moreover, $B_x=k[x^{\pm1},y,v,w]$, and $x$, $y$, $v$ and $w$ are algebraically independent over $k$.
\end{lemma}

\begin{proof}
Let $w'=x^{em}u-p\,\Delta(x,v,x^ez)$. Since $yu=p-P(z)$, $yp=v-x^ez$ and $Q(x,x^ez)=x^{em}P(z)$, we have $yw'=x^{em}(p-P(z))-Q(x,v)+Q(x,x^ez)=x^{em}p-Q(x,v)$, so $w=w'\in B$. In $B_x$, the identities
\[
p=x^{-em}\bigl(yw+Q(x,v)\bigr),\qquad z=x^{-e}(v-yp),\qquad u=x^{-em}\bigl(w+p\,\Delta(x,v,x^ez)\bigr)
\]
express $p$, $z$ and $u$, in this order, as elements of $k[x^{\pm1},y,v,w]$. Hence $B_x=k[x^{\pm1},y,v,w]$, and since $B_x$ has transcendence degree $4$, the elements $x$, $y$, $v$ and $w$ are algebraically independent.
\end{proof}

The next lemma is a version of Hensel's lemma modulo a power of an element $x$.

\begin{lemma}\label{lem:hensel}
Let $R$ be a ring, let $x\in R$, let $N\ge0$, and let $\Sigma\in R[W]$ be congruent modulo $xR[W]$ to an element of $R$. Let $W_*=\Sigma^{\circ N}(0)\in R$, where $\Sigma^{\circ j}$ is the $j$-fold composition of $\Sigma$, and let $J$ be an indeterminate.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is $M\in R[J]$ with $\Sigma(W_*+x^NJ)-W_*-x^NJ=x^NM(J)$.
\item Let $S$ be an $R$-algebra, and let $w,c\in S$ satisfy $w-\Sigma(w)=x^Nc$. Then there is $\zeta\in S$ with $w=W_*+x^N\zeta$ and $x^N(M(\zeta)+c)=0$. In particular, $c=-M(\zeta)$ if $x$ is a non-zero-divisor on $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
For every $R$-algebra $S$ and all $a,b\in S$, the difference $\Sigma(a)-\Sigma(b)$ lies in $x(a-b)S$, and hence $\Sigma^{\circ j}(a)-\Sigma^{\circ j}(b)$ lies in $x^j(a-b)S$. For part~(a), with $S=R[J]$, the difference $\Sigma(W_*+x^NJ)-\Sigma(W_*)$ lies in $x^{N+1}JS$, and $\Sigma(W_*)-W_*=\Sigma^{\circ N}(\Sigma(0))-\Sigma^{\circ N}(0)$ lies in $x^NS$. For part~(b), summing $\Sigma^{\circ j}(w)-\Sigma^{\circ(j+1)}(w)\in x^j(w-\Sigma(w))S\subset x^NS$ over $0\le j<N$ gives $w-\Sigma^{\circ N}(w)\in x^NS$, and $\Sigma^{\circ N}(w)-W_*\in x^NS$. Hence $w=W_*+x^N\zeta$ for some $\zeta\in S$, and then part~(a) gives $\Sigma(w)-w=x^NM(\zeta)$, so $x^N(M(\zeta)+c)=0$.
\end{proof}

\begin{lemma}\label{lem:translation}
Let $T$ be an indeterminate over $B$. There is an automorphism $\tau$ of $B[T]$ which fixes $x$, $v$, $w$ and $T$ and maps $y$ to $y+x^{e(m+1)}T$.
\end{lemma}

\begin{proof}
Let $N=e(m+1)$, and for $\mu\in k$, let
\[
Y_\mu=y+x^N\mu T,\qquad p_\mu=p+x^e\mu Tw,\qquad Z_\mu=z-\mu T\bigl(yw+x^{em}p_\mu\bigr)\qquad\text{in }B[T].
\]
By \eqref{eq:w}, we have $x^{em}p_\mu=Y_\mu w+Q(x,v)$ and $Y_\mu p_\mu=v-x^eZ_\mu$, and hence $x^{em}(p_\mu-P(Z_\mu))=Y_\mu(w+p_\mu\Delta(x,v,x^eZ_\mu))$. Since $x$ is prime in $B[T]$ and does not divide $Y_\mu$, there is $U_\mu\in B[T]$ with $x^{em}U_\mu=w+p_\mu\Delta(x,v,x^eZ_\mu)$, and then $Y_\mu U_\mu=p_\mu-P(Z_\mu)$. Let $\tau_\mu$ be the endomorphism of $B[T]$ over $k[T]$ with $x,y,z,u\mapsto x,Y_\mu,Z_\mu,U_\mu$. Then $\tau_\mu(p)=p_\mu$, $\tau_\mu(v)=x^eZ_\mu+Y_\mu p_\mu=v$ and $\tau_\mu(w)=x^{em}U_\mu-p_\mu\Delta(x,v,x^eZ_\mu)=w$.

Let $\mu,\mu'\in k$. The endomorphisms $\tau_{\mu'}\circ\tau_\mu$ and $\tau_{\mu+\mu'}$ fix $x$, $v$, $w$ and $T$, and both map $y$ to $Y_{\mu+\mu'}$. By Lemma~\ref{lem:coords}, every element of $B[T]$ lies in $k[x,y,v,w,T]$ after multiplication by a power of $x$, and $B[T]$ is a domain, so $\tau_{\mu'}\circ\tau_\mu=\tau_{\mu+\mu'}$. In the same way, $\tau_0$ is the identity. Hence $\tau=\tau_1$ is an automorphism with inverse $\tau_{-1}$.
\end{proof}

\begin{lemma}\label{lem:twovar}
Let $D$ be a noetherian ring, let $x\in D$ be a non-zero-divisor, let $N\ge0$, let $\ell\in D[\xi]$, where $\xi$ is an indeterminate, and let $g(\xi)=\xi+x\,\ell(\xi)$. Let $T$ be an indeterminate. Then there is an automorphism of $D[\xi,T]$ over $D$ which maps $\xi$ to $g(\xi)+x^NT$.
\end{lemma}

\begin{proof}
Let $R=D[\eta]$, let $\Sigma(W)=\eta-x\,\ell(W)\in R[W]$, and let $G(\eta)=W_*\in R$ and $M\in R[J]$ be as in Lemma~\ref{lem:hensel}. We view $S=D[\xi,T]$ as an $R$-algebra by $\eta\mapsto g(\xi)+x^NT$. Since $\xi-\Sigma(\xi)=-x^NT$ and $x$ is a non-zero-divisor on $S$, Lemma~\ref{lem:hensel}(b) gives $\zeta\in S$ with
\[
\xi=G\bigl(g(\xi)+x^NT\bigr)+x^N\zeta,\qquad T=M\bigl(g(\xi)+x^NT,\zeta\bigr).
\]
Let $\Phi$ and $\Psi$ be the endomorphisms of $S$ over $D$ with $\Phi(\xi)=g(\xi)+x^NT$, $\Phi(T)=\zeta$, $\Psi(\xi)=G(\xi)+x^NT$ and $\Psi(T)=M(\xi,T)$. The two identities say that $\Phi\circ\Psi$ fixes $\xi$ and $T$, so $\Phi$ is surjective. The ring $S$ is noetherian, so the kernels of the powers of $\Phi$ form a stationary chain, and hence the surjective endomorphism $\Phi$ is injective.
\end{proof}

\begin{proposition}\label{prop:fibration}
Let $\varphi\in k[x,v,w]$, let $F=y+x\varphi$, and let $A=k[x,F]$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The ring $B_x$ equals $k[x^{\pm1},F,v,w]$, and $x$, $F$, $v$ and $w$ are algebraically independent. Hence $A=k^{[2]}$, and $F$ is a strongly residual $x$-variable of $B$.
\item There is an automorphism of $B[T]$ which fixes $x$ and maps $y$ to $F$. Hence $F$ is a $1$-stable $x$-variable of $B$, and $B[T]=A^{[3]}$.
\item The ring $B$ is an $\Aff^2$-fibration over $A$, and $B_x=A_x^{[2]}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For part~(i), Lemma~\ref{lem:coords} and $y=F-x\varphi(x,v,w)$ give $B_x=k[x^{\pm1},F,v,w]$, and these generators are algebraically independent because $B_x$ has transcendence degree $4$. Moreover, the image of $F$ in $B/xB=k[y,z,u]$ is the variable $y$.

For part~(ii), let $D=k[x,z,u]$, so that $B=D[y]$, and write $\varphi(x,v,w)=\ell(y)$ with $\ell\in D[\xi]$, so that $F=g(y)$ for $g(\xi)=\xi+x\,\ell(\xi)$. By Lemma~\ref{lem:twovar}, there is an automorphism $\Phi_1$ of $B[T]=D[y,T]$ over $D$ with $\Phi_1(y)=F+x^{e(m+1)}T$. The automorphism $\tau$ of Lemma~\ref{lem:translation} fixes $x$, $v$ and $w$, so it maps $F$ to $F+x^{e(m+1)}T$. Hence $\sigma=\tau^{-1}\circ\Phi_1$ fixes $x$ and maps $y$ to $F$, and $B[T]=k[x,F,\sigma(z),\sigma(u),\sigma(T)]=A^{[3]}$.

For part~(iii), the $A$-algebra $B$ is finitely generated, and it is flat because it is a direct summand of the free $A$-module $B[T]$. By part~(i), $B_x=A_x[v,w]$, so $\kappa(\pp)\otimes_AB=\kappa(\pp)^{[2]}$ for every prime ideal $\pp$ of $A$ with $x\notin\pp$. If $x\in\pp$, then $\kappa(\pp)\otimes_AB=\kappa(\pp)\otimes_{A/xA}B/xB$, and $B/xB=(A/xA)[z,u]$ because the image of $F$ is $y$.
\end{proof}

\begin{lemma}\label{lem:BF}
Let $\varphi\in k[x,v,w]$, let $F=y+x\varphi$, and let $A=k[x,F]$. There is $\zeta\in B_F$ such that $B_F=k[x,F^{\pm1},v,\zeta]$, and $x$, $F$, $v$ and $\zeta$ are algebraically independent over $k$. Hence $B_F=A_F^{[2]}$, and $B/(F-\gamma)B\cong k^{[3]}$ for every non-zero $\gamma\in k$.
\end{lemma}

\begin{proof}
Let $N=e(m+1)$, let $R=k[x,t^{\pm1},v]$ with indeterminates $x$, $t$ and $v$, and in $R[W]$, let
\[
Y(W)=t-x\varphi(x,v,W),\quad\Lambda(W)=Y(W)^2W+Y(W)\,Q(x,v)-x^{em}v,\quad\Sigma(W)=W-t^{-2}\Lambda(W).
\]
Since $Y(W)\equiv t$ modulo $x$, the polynomial $\Sigma(W)$ is congruent modulo $xR[W]$ to an element of $R$. Let $W_*\in R$ and $M\in R[J]$ be as in Lemma~\ref{lem:hensel}, and view $B_F$ as an $R$-algebra by $x,t,v\mapsto x,F,v$. In $B_F$, we have $Y(w)=y$, so \eqref{eq:w} gives $\Lambda(w)=x^{em}(yp-v)=-x^Nz$, that is, $w-\Sigma(w)=-x^NF^{-2}z$. Since $x$ is a non-zero-divisor of $B_F$, Lemma~\ref{lem:hensel}(b) gives $\zeta\in B_F$ with $w=W_*+x^N\zeta$ and $z=F^2M(\zeta)$.

Let $C=k[x,F^{\pm1},v,\zeta]\subset B_F$. Then $w$, $z$ and $y=F-x\varphi(x,v,w)$ lie in $C$. Since $F$ is a unit of $C$ and $F-y\in xC$, the elements $x$ and $y$, and hence $x^{em}$ and $y$, generate the unit ideal of $C$. The identities $yp=v-x^ez$ and $x^{em}p=yw+Q(x,v)$ therefore show that $p\in C$, and then the identities $yu=p-P(z)$ and $x^{em}u=w+p\,\Delta(x,v,x^ez)$ show that $u\in C$. Hence $C=B_F$, and since $B_F$ has transcendence degree $4$, the elements $x$, $F$, $v$ and $\zeta$ are algebraically independent. For non-zero $\gamma\in k$, the element $F$ is a unit modulo $F-\gamma$, so $B/(F-\gamma)B=B_F/(F-\gamma)B_F\cong k[x,v,\zeta]$.
\end{proof}

\begin{lemma}\label{lem:zerofiber}
Let $n\ge1$. Then $B/f_{P,n,e}B\cong k^{[3]}$.
\end{lemma}

\begin{proof}
Let $f=f_{P,n,e}$ and $\bar B=B/fB$, and denote residue classes by the same letters. Since $x$ is prime in $B$ and $f\equiv y$ modulo $x$, the element $x$ is a non-zero-divisor on $\bar B$. By Proposition~\ref{prop:fibration}(i), applied with $\varphi=x^{n-1}v$, we have $\bar B_x=B_x/fB_x\cong k[x^{\pm1},v,w]$. Hence $\bar B\subset\bar B_x$ is a domain of transcendence degree $3$.

In $\bar B$, we have $y=-x^nv$, and hence $v=x^ez-x^npv$. If $x^j$ divides $v$ for some $j<e$, then this identity shows that $x^{j+1}$ divides $v$. Hence $v=x^es$ for some $s\in\bar B$, and cancelling $x^e$ gives $z=s(1+x^np)$ and $y=-x^{n+e}s$. Let $D_P\in k[Z_1,Z_2]$ satisfy $P(Z_1)-P(Z_2)=(Z_1-Z_2)D_P(Z_1,Z_2)$. Since $z-s=x^nps$ and $yu=-x^{n+e}su$, we have $p=P(s)+x^nsq$ with $q=p\,D_P(z,s)-x^eu$. In $R[\xi]$ with $R=k[a,b]$, let
\[
p_*(\xi)=P(b)+a^nb\,\xi,\qquad z_*(\xi)=b\bigl(1+a^np_*(\xi)\bigr),\qquad H(\xi)=p_*(\xi)\,D_P\bigl(z_*(\xi),b\bigr),
\]
and view $\bar B$ as an $R$-algebra by $a,b\mapsto x,s$. Then $p=p_*(q)$ and $z=z_*(q)$, so $H(q)=q+x^eu$. Since $H$ is congruent modulo $a$ to an element of $R$, Lemma~\ref{lem:hensel}, applied with $a$, $e$ and $H$ in place of $x$, $N$ and $\Sigma$, gives $q_0\in R$, $M\in R[J]$ and $\zeta\in\bar B$ with $q=q_0+x^e\zeta$ and $u=M(\zeta)$. Thus $y=-x^{n+e}s$, $z=z_*(q)$ and $u=M(\zeta)$ lie in $k[x,s,\zeta]$, so $\bar B=k[x,s,\zeta]$. Since $\bar B$ has transcendence degree $3$, the elements $x$, $s$ and $\zeta$ are algebraically independent, and $\bar B\cong k^{[3]}$.
\end{proof}

\section{Leading Forms and Rigidity}\label{sec:proof}

In this section, we choose weights for which the leading form of $F$ is $x^nv_0L(w_0)$, and we show that a non-trivial substitution which fixes $x$ and $v_0$ fixes only elements of $k[x,y,v_0,w_0]$. Throughout, $B=k[x,y,z,u]$, the integers $e\ge1$ and $m\ge2$ are fixed, $c\in k$ is non-zero, and
\[
p_0=yu+cz^m,\qquad v_0=x^ez+yp_0,\qquad w_0=\frac{x^{em}p_0-cv_0^m}{y},\qquad S_0=k[x,y,v_0,w_0].
\]
By Lemma~\ref{lem:coords}, applied to $cz^m$, the element $w_0$ lies in $B$, the ring $B_x$ equals $k[x^{\pm1},y,v_0,w_0]$, and $S_0=k^{[4]}$. Moreover,
\begin{equation}\label{eq:w0}
yw_0+cv_0^m=x^{em}p_0.
\end{equation}
Grade $B$ by
\[
\omega(x)=-(2m-1),\qquad\omega(y)=-em^2,\qquad\omega(z)=e(m-1),\qquad\omega(u)=em(2m-1),
\]
and use the notation of Section~\ref{sec:subst} with $D=B$. For $e=1$, inequality \eqref{eq:ineq} holds exactly when $m\ge2n+1$, because $m(m-1)-n(2m-1)=n-m(2n+1-m)$, and $m(2n+1-m)$ is non-positive for $m\ge2n+1$ and at least $2n$ for $2\le m\le2n$.

\begin{lemma}\label{lem:weights}
The elements $p_0$, $v_0$ and $w_0$ are homogeneous of degrees $em(m-1)$, $-em$ and $0$, respectively, so $S_0\subset\Bneg$ and $z\notin\Bneg$. Let $P\in k[z]$ have degree $m$ and leading coefficient $c$, and let $p$, $v$ and $w$ be as in Section~\ref{sec:family}. Then $\lead p=p_0$, $\lead v=v_0$ and $\lead w=w_0$. Suppose moreover that $n\ge0$ satisfies \eqref{eq:ineq}, that $L$ is a non-zero polynomial in one variable over $k$, that $h$ lies in the ideal of $k[x,v,w]$ generated by $x^e$, $xv$ and $v^2$, and that $F=y+x^n(vL(w)+h)$. Then $\lead F=x^nv_0L(w_0)$.
\end{lemma}

\begin{proof}
The monomials of $p_0$ have degree $em(m-1)$, those of $v_0$ have degree $-em$, and by \eqref{eq:w0}, the element $yw_0$ is homogeneous of degree $-em^2$, so $w_0$ has degree $0$. Write $P=cz^m+P_1$ with $\deg P_1<m$. The monomials of $p-p_0=P_1(z)$ and of $v-v_0=yP_1(z)$ have degrees less than $em(m-1)$ and $-em$, respectively, so $\lead p=p_0$ and $\lead v=v_0$. Write $Q(x,V)=\sum_{i=0}^mc_ix^{e(m-i)}V^i$ with $c_m=c$. A direct computation shows that all components of $x^{em}(p-p_0)$, of $v^m-v_0^m$ and of $x^{e(m-i)}v^i$ with $i<m$ have degree less than $-em^2$. By \eqref{eq:w}, the leading form of $yw=x^{em}p-Q(x,v)$ is therefore $x^{em}p_0-cv_0^m=yw_0$, which is non-zero because its image modulo $x$ is $-cy^m(yu+cz^m)^m$. Hence $\lead w=w_0$.

The element $L(w_0)$ is non-zero and is the component of $L(w)$ of degree $0$, so $\lead{(vL(w))}=v_0L(w_0)$ has degree $-em$. Every component of a product $x^iv^jw^l$ with $i\ge e$, or with $i\ge1$ and $j\ge1$, or with $j\ge2$ has degree at most $-i(2m-1)-jem<-em$. Therefore the leading form of $x^n(vL(w)+h)$ is $x^nv_0L(w_0)$, whose degree $-n(2m-1)-em$ exceeds $\omega(y)=-em^2$ by \eqref{eq:ineq}.
\end{proof}

\begin{lemma}\label{lem:pole}
Let $\Psi$ be a non-trivial substitution of $B$ which fixes $x$ and $v_0$. Then every element of $B$ fixed by $\Psi$ lies in $S_0$.
\end{lemma}

\begin{proof}
We grade the ring $D=B_x=k[x^{\pm1},y,v_0,w_0]$ by giving $x$ the weight $-1$ and $y$, $v_0$ and $w_0$ the weight $0$, and we use the notation of Section~\ref{sec:subst} with $D_0=S_0$. Suppose, to the contrary, that some $b\in B$ fixed by $\Psi$ does not lie in $S_0$. Since $b\in D$, there is a smallest integer $r\ge1$ with $x^rb\in S_0$, and write $x^rb=G+xE$ with $G\in k[y,v_0,w_0]$ and $E\in S_0$; then $G\neq0$ by the minimality of $r$.

Let $\rho\colon S_0\to\Wc(D)[T]$ be the restriction of $\Psi$. It is non-trivial, for otherwise $x^j\Psi(b')=\Psi(x^jb')=x^jb'$ for every $b'\in B$, with $j$ such that $x^jb'\in S_0$. By Lemma~\ref{lem:leadsub}, there is a non-trivial substitution $\Theta$ of $S_0$ in $D$ which fixes the leading forms $x$, $v_0$ and $G$ of the elements $x$, $v_0$ and $x^rb$ fixed by $\rho$. Let $\epsilon\colon D\to k[y,v_0,w_0]$ be the homomorphism over $k[y,v_0,w_0]$ with $\epsilon(x)=1$, and let $\theta$ be the restriction of $\epsilon[T]\circ\Theta$ to $k[y,v_0,w_0]$, a substitution which fixes $v_0$ and $G$. The substitution $\Theta$ fixes $x$ and moves one of $y$, $v_0$ and $w_0$, say $a$. By \eqref{eq:leadsub}, every coefficient of $\Theta(a)$ is homogeneous, that is, a power of $x$ times an element of $k[y,v_0,w_0]$, which $\epsilon$ maps to that element. Hence $\theta$ moves $a$.

We show that $H=yw_0+cv_0^m$ divides $G$ in $k[y,v_0,w_0]$. Let $\tilde G\in k[Y,V,W]$ satisfy $G=\tilde G(y,v_0,w_0)$, let $\tilde H=YW+cV^m$, and let $\psi\colon B\to k(Y,V)$ be the homomorphism with $\psi(x)=\psi(z)=0$, $\psi(y)=Y$ and $\psi(u)=V/Y^2$. Then $\psi(v_0)=V$, and $\psi(H)=\psi(x^{em}p_0)=0$ gives $\psi(w_0)=-cV^m/Y$. Since $G\in xB$, we obtain $\tilde G(Y,V,-cV^m/Y)=\psi(G)=0$, so $\tilde H$ divides $\tilde G$ in $k(Y,V)[W]$. As a polynomial in $W$ over $k[Y,V]$, the polynomial $\tilde H$ is primitive, since $Y$ and $cV^m$ have no common factor, so Gauss's lemma shows that $\tilde H$ divides $\tilde G$ in $k[Y,V,W]$.

By Lemma~\ref{lem:factorial}, the substitution $\theta$ fixes $H$, hence $yw_0=H-cv_0^m$, and hence $y$ and $w_0$. Thus $\theta$ fixes the generators $y$, $v_0$ and $w_0$ and is trivial, a contradiction.
\end{proof}

\section{Formal Neighborhoods of the Origin}\label{sec:formal}

In this section, we show that the fibrations of Theorem~\ref{thm:main} are not trivial over \'etale neighborhoods or local rings of the origin, and that $F$ is not a variable. Throughout, $k$, $B$, $P$, $m$, $n$, $L$, $h$ and $F$ are as in Theorem~\ref{thm:main}, and $c$ is the leading coefficient of $P$; we keep the notation of Section~\ref{sec:proof}. Let $K$ be a field containing $k$, let $B_K=K[x,y,z,u]$, graded by $\omega$, let $\Wc=\Wc(B_K)$, and let $\Wneg\subset\Wc$ be the subring of sums whose components all have non-positive degree.

Let $l\ge1$, and let $g_1,\dots,g_l\in B$ be elements of negative degree, one of which is $F$. Let $k[\mathbf t]=k[t_1,\dots,t_l]$ act on $B$ by $t_i\mapsto g_i$, let $R=K[[t_1,\dots,t_l]]$, and let $C=R\otimes_{k[\mathbf t]}B$. Every component of a monomial $g^\alpha=g_1^{\alpha_1}\cdots g_l^{\alpha_l}$ has degree at most $-|\alpha|$. Hence, for $r=\sum_\alpha r_\alpha t^\alpha\in R$, the sum $\eta(r)=\sum_\alpha r_\alpha g^\alpha$ is a well-defined element of $\Wneg$. For $M\ge0$, let $r^{(M)}\in K[\mathbf t]$ be the sum of the terms of $r$ of total degree at most $M$. Then
\begin{equation}\label{eq:trunc}
\deg\bigl(\eta(r)-r^{(M)}(g)\bigr)=\deg\eta\bigl(r-r^{(M)}\bigr)\le-(M+1),
\end{equation}
and in all degrees at least $-M$, both $\eta(r)\eta(r')$ and $\eta(rr')$ agree with $r^{(M)}(g)\,r'^{(M)}(g)$ for $r'\in R$. Hence $\eta\colon R\to\Wneg$ is a homomorphism of $K$-algebras. It maps $t_i$ to $g_i$, so there is a homomorphism $\pi\colon C\to\Wc$ with $\pi(r\otimes b)=\eta(r)b$. Let $\iota\colon B_K\to C$ be the homomorphism with $\iota(b)=1\otimes b$ for $b\in B$. Then $\pi\circ\iota$ is the inclusion $B_K\subset\Wc$.

\begin{proposition}\label{prop:formal}
For every integer $N\ge2$, the $R$-algebra $C$ is not isomorphic to $R^{[N]}$.
\end{proposition}

\begin{proof}
Suppose, to the contrary, that $C=R[q_1,\dots,q_N]=R^{[N]}$. Since $\pi(\iota(z))=z$ has positive degree, $\pi(C)=\pi(R)[\pi(q_1),\dots,\pi(q_N)]$ is not contained in $\Wneg$, so after renumbering, $\pi(q_1)\notin\Wneg$. Then $\delta=\deg\pi(q_1)$ is positive, and the leading form $\chi$ of $\pi(q_1)$ is homogeneous of degree $\delta$.

Let $\Phi\colon C\to C[T]$ be the homomorphism of $R[q_1,q_3,\dots,q_N]$-algebras with $\Phi(q_2)=q_2+T$, let $\pi[T]$ apply $\pi$ to coefficients, and let $\rho=\pi[T]\circ\Phi\circ\iota\colon B_K\to\Wc[T]$. The constant term of $\rho(b)$ is $b$. Since $\iota(F)$ lies in $R$, which $\Phi$ fixes, $\rho$ fixes $F$. If $\rho$ fixed every element of $B_K$, then $\pi[T]\circ\Phi$ and $\pi$ would agree on $R$ and on $\iota(B_K)$, which generate $C$, although they differ at $q_2$. Hence $\rho$ moves some element of $B_K$. By Lemma~\ref{lem:leadsub}, applied with $D_0=D=B_K$, there are a rational number $d$ and a non-trivial substitution $\Psi$ of $B_K$ such that \eqref{eq:leadsub} holds for $\rho$.

We show that $\Psi$ fixes $\chi$. Write $q_1=\sum_ir_i\,\iota(b_i)$ with $r_i\in R$ and non-zero $b_i\in B$, let $\beta=\max_i\deg b_i$, choose $M\ge0$ with $\beta-(M+1)<\delta$, and let $a=\sum_ir_i^{(M)}(g)\,b_i\in B_K$. By \eqref{eq:trunc}, all components of $\pi(q_1)-a=\sum_i\eta(r_i-r_i^{(M)})\,b_i$ have degree at most $\beta-(M+1)<\delta$, so $\lead a=\chi$. Since $\Phi$ is $R$-linear and fixes $q_1$,
\[
\rho(a)=\pi(q_1)-\sum_i\eta\bigl(r_i-r_i^{(M)}\bigr)\,\rho(b_i).
\]
For $j\ge1$, the coefficient $\rho_j(a)$ of $T^j$ is therefore $-\sum_i\eta(r_i-r_i^{(M)})\,\rho_j(b_i)$, which has degree less than $\delta+jd$ by \eqref{eq:trunc} and \eqref{eq:leadsub}. By \eqref{eq:leadsub} for $a$, we get $\Psi_j(\chi)=(\rho_j(a))_{\delta+jd}=0$ for $j\ge1$, so $\Psi$ fixes $\chi$.

By Lemma~\ref{lem:leadsub}, $\Psi$ also fixes $\lead F=x^nv_0L(w_0)$ (Lemma~\ref{lem:weights}, over $K$), which is divisible by $xv_0$ because $n\ge1$. Lemma~\ref{lem:factorial} shows that $\Psi$ fixes $x$ and $v_0$, and Lemma~\ref{lem:pole}, over $K$, shows that $\chi$ lies in $K[x,y,v_0,w_0]\subset(B_K)_{\le0}$. This contradicts the fact that $\chi$ is homogeneous of positive degree.
\end{proof}

The following lemma reduces \'etale neighborhoods and local rings to formal neighborhoods.

\begin{lemma}\label{lem:transfer}
Let $l$ and $N$ be positive integers, let $B'$ be an algebra over $k[\mathbf t]=k[t_1,\dots,t_l]$, and let $\mm_{\mathbf t}=(t_1,\dots,t_l)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $E$ be an \'etale $k[\mathbf t]$-algebra, and let $\qq$ be a prime ideal of $E$ lying over $\mm_{\mathbf t}$. If $E\otimes_{k[\mathbf t]}B'\cong E^{[N]}$ as $E$-algebras, then $K[[\mathbf t]]\otimes_{k[\mathbf t]}B'\cong K[[\mathbf t]]^{[N]}$ for some field $K$ containing $k$.
\item If $k[\mathbf t]_{\mm_{\mathbf t}}\otimes_{k[\mathbf t]}B'\cong k[\mathbf t]_{\mm_{\mathbf t}}^{[N]}$, then $k[[\mathbf t]]\otimes_{k[\mathbf t]}B'\cong k[[\mathbf t]]^{[N]}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For part~(a), let $K=\kappa(\qq)$ and $S=K[[\mathbf t]]$. Both $k[\mathbf t]\to S\to S/\mm_{\mathbf t}S=K$ and $k[\mathbf t]\to E\to\kappa(\qq)=K$ equal the composition of $k[\mathbf t]\to k$ with the inclusion $k\subset K$, so Theorem~\ref{thm:lift}, applied with $\sigma$ the identity of $K$, gives a homomorphism of $k[\mathbf t]$-algebras $E\to S$, and $S\otimes_{k[\mathbf t]}B'\cong S\otimes_E(E\otimes_{k[\mathbf t]}B')\cong S^{[N]}$. For part~(b), the homomorphism $k[\mathbf t]\to k[[\mathbf t]]$ maps $k[\mathbf t]\setminus\mm_{\mathbf t}$ to units, so it factors through $k[\mathbf t]_{\mm_{\mathbf t}}$, and the same computation applies.
\end{proof}

\begin{corollary}\label{cor:etale}
Let $A=k[x,F]$ and $\mm=(x,F)A$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $E$ be an \'etale $A$-algebra, and let $\qq$ be a prime ideal of $E$ lying over $\mm$. Then $E\otimes_AB$ is not isomorphic to $E^{[2]}$ as an $E$-algebra. Moreover, $B\otimes_AA_\mm$ is not isomorphic to $A_\mm^{[2]}$.
\item Let $E$ be an \'etale $k[F]$-algebra, and let $\qq$ be a prime ideal of $E$ lying over $Fk[F]$. Then $E\otimes_{k[F]}B$ is not isomorphic to $E^{[3]}$ as an $E$-algebra. Moreover, $B\otimes_{k[F]}k[F]_{(F)}$ is not isomorphic to $k[F]_{(F)}^{[3]}$.
\item The polynomial $F$ is not a variable of $B$.
\end{enumerate}
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:weights}, the elements $x$ and $F$ have negative degrees, and by Proposition~\ref{prop:fibration}(i), the homomorphism $k[s,t]\to A$ with $s\mapsto x$ and $t\mapsto F$ is an isomorphism. Part~(a) follows from Lemma~\ref{lem:transfer} and Proposition~\ref{prop:formal} with $(g_1,g_2)=(x,F)$ and $N=2$, and part~(b) with $g_1=F$ and $N=3$. If $B=k[F]^{[3]}$, then $k[[t]]\otimes_{k[F]}B\cong k[[t]]^{[3]}$, which contradicts Proposition~\ref{prop:formal} with $K=k$, $g_1=F$ and $N=3$; this proves part~(c).
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:consequences}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\varphi=x^{n-1}(vL(w)+h)\in k[x,v,w]$, so that $F=y+x\varphi$. Part~(i) follows from Proposition~\ref{prop:fibration}(i) and~(ii) and Corollary~\ref{cor:etale}(c).

For part~(ii), Proposition~\ref{prop:fibration} shows that $A=k^{[2]}$, that $B$ is an $\Aff^2$-fibration over $A$ and that $B_x=A_x^{[2]}$, and Lemma~\ref{lem:BF} gives $B_F=A_F^{[2]}$. Every prime ideal $\pp\neq(x,F)A$ omits $x$ or $F$, so $B\otimes_AA_\pp$ is a localization of $B_x$ or $B_F$, and hence $B\otimes_AA_\pp=A_\pp^{[2]}$. The remaining statements are Corollary~\ref{cor:etale}(a).

For part~(iii), suppose that an automorphism $\sigma$ of $B$ maps $(F-\gamma)B$ onto $xB$. Then $\sigma(F)-\gamma=ax$ with $a\in k^*$, so $F=\sigma^{-1}(ax+\gamma)$ is a variable, contradicting part~(i). The fibers are described by Lemmas~\ref{lem:BF} and~\ref{lem:zerofiber}.

For part~(iv), Lemma~\ref{lem:BF} gives $B_F=k[F^{\pm1}][x,v,\zeta]=k[F,F^{-1}]^{[3]}$, and the second statement is Corollary~\ref{cor:etale}(b). Suppose that $L=1$ and $h=0$. The $k[F]$-algebra $B$ is finitely generated. Since $F\equiv y$ modulo $x$, the element $F$ is transcendental over $k$, so the domain $B$ is a torsion-free module over the principal ideal domain $k[F]$, and hence flat. For a prime ideal $\pp\neq Fk[F]$, the element $F$ is a unit in $\kappa(\pp)$, so $\kappa(\pp)\otimes_{k[F]}B=\kappa(\pp)\otimes_{k[F,F^{-1}]}B_F=\kappa(\pp)^{[3]}$, and for $\pp=Fk[F]$, Lemma~\ref{lem:zerofiber} gives $\kappa(\pp)\otimes_{k[F]}B=B/FB\cong k^{[3]}$. Hence $B$ is an $\Aff^3$-fibration over $k[F]$, and by Corollary~\ref{cor:etale}(b), it is not locally trivial in the \'etale topology.
\end{proof}

\section{Formal Verification}\label{sec:lean}

Every numbered result of this paper has been formally verified in Lean~4 with the Mathlib library, over every field and with exactly the stated hypotheses; the formalization is available at \url{https://github.com/moulin1024/mymath/tree/main/01-etale-fibrations}. The formal proofs follow the arguments above. The standard facts we use are taken from Mathlib, namely the theorem on transcendence bases behind the fact stated after Theorem~\ref{thm:lift}, Gauss's lemma, the Hilbert basis theorem and the flatness of torsion-free modules over principal ideal domains; the statement that a surjective endomorphism of a noetherian ring is injective, which Mathlib contains only for modules, and Theorem~\ref{thm:lift} were proved in the formalization. Table~\ref{tab:lean} lists the Lean declarations, all in the namespace \lean{EtaleFibrations}; the main results depend only on the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The file \lean{ComparatorChallenges/EtaleFibrations.lean} restates Theorem~\ref{thm:main}, Corollary~\ref{cor:venereau} and the case of the quartic using only Mathlib, so that Comparator can check the formal proofs against these statements. Two consequences discussed in the introduction rest on cited results and were not formalized: the passage from strongly residual to residual variables \cite[Remark~2]{L14}, and the bearing of Theorem~\ref{thm:main} on the conjectures and questions cited there.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.66\textwidth}@{}}
\toprule
Result & Lean declarations\\
\midrule
Theorem~\ref{thm:main} & \lean{theorem\_\allowbreak{}1\_\allowbreak{}1\_\allowbreak{}i}, \lean{theorem\_\allowbreak{}1\_\allowbreak{}1\_\allowbreak{}ii}, \lean{theorem\_\allowbreak{}1\_\allowbreak{}1\_\allowbreak{}iii}, \lean{theorem\_\allowbreak{}1\_\allowbreak{}1\_\allowbreak{}iv}, \lean{Stable.flat\_\allowbreak{}line}\\
Corollary~\ref{cor:venereau} & \lean{corollary\_\allowbreak{}1\_\allowbreak{}1}\\
Theorem~\ref{thm:lift} & \lean{HenselianLocalRing.\allowbreak{}exists\_\allowbreak{}lift\_\allowbreak{}of\_\allowbreak{}etale\_\allowbreak{}of\_\allowbreak{}residueField}, \lean{HenselianLocalRing.\allowbreak{}of\_\allowbreak{}isAdicComplete}\\
Transcendence degree (Section~\ref{sec:prelim}) & \lean{TrDeg.algebraicIndependent\_\allowbreak{}of\_\allowbreak{}pow\_\allowbreak{}mul\_\allowbreak{}mem}\\
Lemma~\ref{lem:factorial} & \lean{fixed\_\allowbreak{}of\_\allowbreak{}mul\_\allowbreak{}fixed}\\
Lemma~\ref{lem:leadsub} & \lean{leading\_\allowbreak{}substitution}\\
Lemma~\ref{lem:coords} & \lean{Fam.y\_\allowbreak{}mul\_\allowbreak{}w}, \lean{Coords.sat\_\allowbreak{}eq\_\allowbreak{}top}, \lean{Coords.algebraicIndependent\_\allowbreak{}xyvw}\\
Lemma~\ref{lem:hensel} & \lean{Hensel.M\_\allowbreak{}spec}, \lean{Hensel.exists\_\allowbreak{}eq}\\
Lemma~\ref{lem:translation} & \lean{Translation.tau}, \lean{Translation.tau\_\allowbreak{}spec}\\
Lemma~\ref{lem:twovar} & \lean{Stability.exists\_\allowbreak{}stability\_\allowbreak{}aut}, \lean{Stability.injective\_\allowbreak{}of\_\allowbreak{}surjective}\\
Proposition~\ref{prop:fibration} & \lean{Coords.kappa\_\allowbreak{}injective}, \lean{Coords.isStronglyResidualXVar}, \lean{Stable.isStableXVar\_\allowbreak{}F$\varphi$}, \lean{Stable.flat\_\allowbreak{}plane}\\
Lemma~\ref{lem:BF} & \lean{LocF.$\theta$e}, \lean{LocF.algebraicIndependent\_\allowbreak{}xFv$\zeta$}, \lean{LocF.fiber\_\allowbreak{}ne\_\allowbreak{}zero}\\
Lemma~\ref{lem:zerofiber} & \lean{zeroFiber}\\
Lemma~\ref{lem:weights} & \lean{Fam.lead\_\allowbreak{}p}, \lean{Fam.lead\_\allowbreak{}v}, \lean{Fam.lead\_\allowbreak{}w}, \lean{Fam.lead\_\allowbreak{}F}\\
Lemma~\ref{lem:pole} & \lean{Pole.mem\_\allowbreak{}range\_\allowbreak{}of\_\allowbreak{}fixed}\\
Proposition~\ref{prop:formal} & \lean{not\_\allowbreak{}polynomial\_\allowbreak{}core}\\
Lemma~\ref{lem:transfer} & \lean{exists\_\allowbreak{}trivial\_\allowbreak{}powerSeries\_\allowbreak{}of\_\allowbreak{}etale}, \lean{trivial\_\allowbreak{}powerSeries\_\allowbreak{}of\_\allowbreak{}atPrime}\\
Corollary~\ref{cor:etale} & \lean{etale\_\allowbreak{}not\_\allowbreak{}polynomial}, \lean{atPrime\_\allowbreak{}not\_\allowbreak{}polynomial}, \lean{line\_\allowbreak{}etale\_\allowbreak{}not\_\allowbreak{}polynomial}, \lean{not\_\allowbreak{}isVar\_\allowbreak{}F}\\
\bottomrule
\end{tabular}
\caption{Lean declarations for the numbered results.}\label{tab:lean}
\end{table}

\section*{Disclosure of AI Usage}

The example $f_{z^3,1}$ and a first proof that it is not a variable were found by ProveX, a multi-agent AI proving system, working from Family~049 of OpenAI's problem collection \cite{OAI049}; AI tools also assisted in extending that proof, in the literature review and in the writing, all identities were checked by computer algebra, and the author takes full responsibility for the content of this paper. Every numbered result of this paper, including Theorem~\ref{thm:main} and Corollary~\ref{cor:venereau}, was formally verified over every field in Lean~4 with the Mathlib library, with the help of Claude Opus~5.5 (Section~\ref{sec:lean}).


\begin{thebibliography}{99}
\footnotesize

\bibitem{ADWW} A.~Asok, A.~Dubouloz, M.~Wendt and T.~Wittich, On biregular cancellation: reconsidering the theorem economy, arXiv:2612.13509 (2026).

\bibitem{BCW} H.~Bass, E.H.~Connell and D.L.~Wright, Locally polynomial algebras are symmetric algebras, Invent. Math. 38 (1977), 279--299.

\bibitem{BD93} S.M.~Bhatwadekar and A.K.~Dutta, On residual variables and stably polynomial algebras, Comm. Algebra 21 (1993), 635--645.

\bibitem{BP} J.~Blanc and P.-M.~Poloni, Bivariables and V\'en\'ereau polynomials, Ann. Fac. Sci. Toulouse Math. (6) 31 (2022), 1391--1418.

\bibitem{DF} D.~Daigle and G.~Freudenburg, Families of affine fibrations, Symmetry and Spaces, Progr. Math. 278, Birkh\"auser, Boston, 2010, pp.~35--43.

\bibitem{DW} I.V.~Dolgachev and B.Ju.~Weisfeiler, Unipotent group schemes over integral rings, Izv. Akad. Nauk SSSR Ser. Mat. 38 (1974), 757--799; English transl. Math. USSR Izv. 8 (1974), 761--800.

\bibitem{Dub} A.~Dubouloz, $\Aff^2$-fibrations between affine spaces are trivial $\Aff^2$-bundles, arXiv:1704.04440 (2017).

\bibitem{DL} A.K.~Dutta and A.~Lahiri, On residual and stable coordinates, J. Pure Appl. Algebra 225 (2021), 106707.

\bibitem{Gu} N.~Gupta, The Zariski cancellation problem and related problems in affine algebraic geometry, Proceedings of the ICM 2022, Vol.~3, EMS Press, 2023, pp.~1578--1598.

\bibitem{KML07} S.~Kaliman and L.~Makar-Limanov, AK-invariant of affine domains, Affine Algebraic Geometry (Osaka, Japan), Osaka University Press, 2007, pp.~231--255.

\bibitem{KVZ} S.~Kaliman, S.~V\'en\'ereau and M.~Zaidenberg, Simple birational extensions of the polynomial algebra $\C^{[3]}$, Trans. Amer. Math. Soc. 356 (2004), 509--555; arXiv:math/0104204.

\bibitem{KZ04} S.~Kaliman and M.~Zaidenberg, V\'en\'ereau polynomials and related fiber bundles, J. Pure Appl. Algebra 192 (2004), 275--286.

\bibitem{L13} D.~Lewis, V\'en\'ereau-type polynomials as potential counterexamples, J. Pure Appl. Algebra 217 (2013), 946--957.

\bibitem{L14} D.~Lewis, Strongly residual coordinates over $A[x]$, Automorphisms in Birational and Affine Geometry, Springer Proc. Math. Stat. 79, Springer, Cham, 2014, pp.~407--430.

\bibitem{ML} L.~Makar-Limanov, On the hypersurface $x+x^2y+z^2+t^3=0$ in $\C^4$ or a $\C^3$-like threefold which is not $\C^3$, Israel J. Math. 96 (1996), 419--429.

\bibitem{OAI047} OpenAI, An explicit failure of complex affine-space cancellation, preprint, September 23, 2026, \url{https://github.com/openai/math/blob/main/preprints/An-explicit-failure-of-complex-affine-space-cancellation-September-23-2026/paper.pdf}.

\bibitem{OAI049} OpenAI, A stable coordinate that is not a coordinate in four variables, preprint, October 5, 2026, \url{https://github.com/openai/math/blob/main/preprints/A-stable-coordinate-that-is-not-a-coordinate-in-four-variables-October-5-2026/stable-coordinate-four-variables.pdf}.

\bibitem{Q} D.~Quillen, Projective modules over polynomial rings, Invent. Math. 36 (1976), 167--171.

\bibitem{Sat83} A.~Sathaye, Polynomial ring in two variables over a D.V.R.: a criterion, Invent. Math. 74 (1983), 159--168.

\bibitem{Stacks} The Stacks Project Authors, The Stacks Project, \url{https://stacks.math.columbia.edu}, 2026.

\bibitem{Su} A.A.~Suslin, Projective modules over polynomial rings are free, Dokl. Akad. Nauk SSSR 229 (1976), 1063--1066; English transl. Soviet Math. Dokl. 17 (1976), 1160--1164.

\bibitem{V} S.~V\'en\'ereau, Automorphismes et variables de l'anneau de polyn\^omes $A[y_1,\dots,y_n]$, Ph.D. thesis, Institut Fourier, Universit\'e Joseph Fourier, Grenoble, 2001.

\end{thebibliography}
\end{document}